\documentclass[11pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage[margin=1.1in]{geometry}
\usepackage{amssymb,booktabs,microtype}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}

\numberwithin{equation}{section}
\newcommand{\E}{\mathbb{E}}
\newcommand{\R}{\mathbb{R}}

\title[Positive generalized-corner spherical designs]{Sharp dimension thresholds for positive generalized-corner spherical designs}
\author{Philip Youssef}
\urladdr{https://orcid.org/0009-0006-8507-2282}
\date{31 December 2026}

\begin{document}

\begin{abstract}
A generalized corner vector on the unit sphere $S^{n-1}\subset\R^n$ is one whose nonzero coordinates all have the same magnitude, with at most one exception. For every $n\ge3$ we determine the largest degree of a cubature rule for the uniform measure that has strictly positive weights and is supported on finitely many orbits of generalized corner vectors under signed coordinate permutations. The maximum is $17$ for $n=3$, $13$ for $n=4$, $11$ for $5\le n\le27$, $9$ for $28\le n\le52$, and $7$ for $n\ge53$. For $n=3$ the bound is due to Heo and Xu and the rule to Lebedev, and many of the rules that attain the other values are due to Bajnok, to Sawa and Xu, and to Tanino, Tamaru, Hirao and Sawa. New here are the upper bounds for $n\ge4$, which hold for any number of orbits, and the rules of degree $11$ for $25\le n\le27$ and of degree $9$ for $46\le n\le52$. The bound for $n=4$ gives a negative answer to a problem of Tanino et al., who asked whether such a rule of degree $15$ exists on $S^3$ with more than five orbits of vectors that do have an exceptional coordinate. Each new upper bound comes from one explicit symmetric polynomial that has negative mean on the sphere and is nonnegative at every generalized corner vector. The finite certificates use exact integer arithmetic and are also checked in Lean~4.
\end{abstract}

\maketitle

\section{Introduction}

\subsection{Background}
A \emph{cubature rule of degree $t$} for the sphere $S^{n-1}$ replaces the average of a function over the sphere by a finite weighted sum of its values, and is exact for every polynomial of degree at most $t$ in the coordinates. Rules with positive weights are numerically stable, and they are also called weighted spherical designs. A standard way to build them is to impose a finite symmetry group, so that far fewer moment equations remain. For the group $B_n$ of signed coordinate permutations, the classical \emph{corner-vector method} uses orbits of the vectors $(1,\dots,1,0,\dots,0)/\sqrt{s}$. Bajnok \cite{Bajnok} proved that rules built from these orbits alone never exceed degree $7$ and gave rules of degree $7$ in every dimension $n\ge3$.

To reach higher degrees one can let one coordinate have a different magnitude. For parameters $0\le s<n$ and $x>0$ put
\begin{equation}\label{eq:v}
 v(s,x)=\frac{(\sqrt{x},\,\overbrace{1,\ldots,1}^{s},\,0,\ldots,0)}{\sqrt{s+x}}\in S^{n-1}.
\end{equation}
We call every vector in the $B_n$-orbit of some $v(s,x)$ a \emph{generalized corner vector}. The ordinary corner vectors are the case $x=1$. This is the family studied by Tanino, Tamaru, Hirao and Sawa \cite[Eq.~(1)]{TTHS}, with $x$ the square of their magnitude parameter. Earlier, Sawa and Xu \cite{SawaXu} combined one exceptional orbit with ordinary corners.

In this paper a \emph{positive rule} is a cubature rule for the uniform probability measure on $S^{n-1}$ with strictly positive weights, supported on finitely many $B_n$-orbits of generalized corner vectors, with constant weight on each orbit. Tanino et al.\ require positive weights in \cite[Definition~2.2]{TTHS}. They prove that a positive rule has degree at most $15$ when $n\ge4$ \cite[Theorem~3.1]{TTHS}, give rules of degree $13$ on $S^3$ with five orbits, and ask in \cite[Problem~6.1]{TTHS} whether a rule of degree $15$ on $S^3$ exists with more than five proper orbits, that is, orbits with $x\ne1$.

\subsection{Result}

\begin{theorem}\label{thm:main}
The largest degree of a positive rule on $S^{n-1}$ is as follows.
\begin{center}
\begin{tabular}{@{}lr@{}}
\toprule
Number of coordinates $n$ & Maximum degree\\
\midrule
$3$ & $17$\\
$4$ & $13$\\
$5\le n\le 27$ & $11$\\
$28\le n\le 52$ & $9$\\
$n\ge 53$ & $7$\\
\bottomrule
\end{tabular}
\end{center}
\end{theorem}

In particular no positive rule on $S^3$ has degree $14$ or $15$, for any number of orbits. This answers \cite[Problem~6.1]{TTHS} in the negative. Positivity is essential to the argument: Tanino et al.\ note, citing Keast, that rules of degree $15$ with some negative weights exist on $S^3$. For $n=2$ the degree is unbounded, because every point of the circle is a generalized corner vector and regular polygons whose number of vertices is a multiple of four are allowed when aligned with the axes.

\subsection{What was known}
Parts of Theorem~\ref{thm:main} are due to others.
\begin{itemize}
\item \emph{$n=3$.} The whole row is known. Heo and Xu \cite[Theorem~2.1]{HeoXu} prove the bound $17$, which is also stated in \cite[Remark~3.2]{TTHS}. Their Table~2.1 lists a positive rule of degree $17$ with $110$ points of the allowed shapes, which they attribute to Lebedev. We reprove both facts.
\item \emph{$n=4$.} Tanino et al.\ \cite[\S6]{TTHS} give two positive rules of degree $13$, in decimals. The bound $13$ is new. We also give another rule, with exact rational data.
\item \emph{$5\le n\le27$.} Sawa and Xu \cite[\S6]{SawaXu} give positive rules of degree $11$ for $4\le n\le24$, each with one exceptional orbit, and prove that rules with one exceptional orbit cannot exceed degree $11$ \cite[Theorem~3.6]{SawaXu}. The bound $11$ for any number of orbits is new, and so are the rules for $n=25,26,27$.
\item \emph{$28\le n\le52$.} Sawa and Xu \cite[\S5]{SawaXu} give positive rules of degree $9$ in a list of dimensions that ends at $n=45$. Lemma~\ref{lem:proj} below fills the gaps in that list. The bound $9$ is new, and so are the rules for $46\le n\le52$.
\item \emph{$n\ge53$.} The rules of degree $7$ are due to Bajnok \cite[Proposition~19]{Bajnok}. The bound $7$ in the presence of exceptional orbits is new.
\end{itemize}
Hoegfeldt \cite{Hoegfeldt} has concurrently studied a different question, the least number of orbits of fully symmetric rules on the sphere in degrees $14$ through $39$ with weights of either sign. The deposited file is restricted and we have read only its public abstract, which does not mention positive weights or the restriction to one exceptional coordinate.

We do not minimize the number of points. The thresholds $27$ and $52$ come out of the computation, and we know no conceptual explanation for them.

\subsection{Method}
The upper bounds use duality. If a polynomial has negative mean on the sphere but is nonnegative at every generalized corner vector, no positive rule of that degree can exist. After symmetrization the search space is a small space of symmetric polynomials, and nonnegativity becomes a finite list of one-variable conditions. Section~\ref{sec:red} reduces the theorem to four upper bounds and a few constructions, Section~\ref{sec:mom} gives the moment formulas, and Sections~\ref{sec:upper} and~\ref{sec:lower} prove the bounds and construct the rules. Section~\ref{sec:rot} draws a consequence for averages over three-dimensional rotations.

\section{Reductions}\label{sec:red}

\subsection{Symmetric polynomials in squares}
Because orbits are invariant under sign changes, a positive rule integrates every monomial with an odd exponent correctly. Hence a rule that is exact in degree $2k$ is exact in degree $2k+1$. It suffices to test homogeneous polynomials of degree $2k$, since a monomial of lower even degree can be multiplied by a power of $\sum u_i^2=1$. Averaging over $B_n$ then leaves the symmetric homogeneous polynomials of degree $k$ in the variables $y_i=u_i^2$.

The same averaging shows that the upper bounds below also apply to positive weights that vary within an orbit, or to rules using only some points of an orbit, because symmetrizing such a rule gives an orbit rule.

\subsection{Projection}
\begin{lemma}\label{lem:proj}
If a positive rule of degree $2k+1$ with $k\ge1$ exists on $S^{N-1}$, then one exists on $S^{n-1}$ for every $2\le n<N$.
\end{lemma}

\begin{proof}
Let the rule have points $p_j$ and weights $w_j$, and let $v_j\in\R^n$ be the first $n$ coordinates of $p_j$. Let $U$ be uniform on $S^{N-1}$ and let $U'$ be its first $n$ coordinates. By rotational symmetry $\Theta=U'/\|U'\|$ is uniform on $S^{n-1}$ and independent of $\|U'\|$. For a homogeneous polynomial $f$ of degree $2k$ in $n$ variables,
\[
 \sum_{v_j\ne0} w_j\|v_j\|^{2k} f\!\left(\frac{v_j}{\|v_j\|}\right)=\sum_j w_j f(v_j)=\E f(U')=\E\|U'\|^{2k}\;\E f(\Theta).
\]
Taking $f=\|\cdot\|^{2k}$ gives $\sum_j w_j\|v_j\|^{2k}=\E\|U'\|^{2k}>0$. So the points $v_j/\|v_j\|$ with the weights $w_j\|v_j\|^{2k}$, divided by their sum and added up where points coincide, integrate every homogeneous polynomial of degree $2k$ exactly. The projected weighted set is invariant under $B_n$. Each $v_j/\|v_j\|$ is again a generalized corner vector, and it is an ordinary corner vector if the exceptional coordinate was removed.
\end{proof}

Thus an upper bound in one dimension holds in all higher dimensions, and a construction in one dimension gives constructions in all lower dimensions. Theorem~\ref{thm:main} follows from two propositions.

\begin{proposition}\label{prop:upper}
There is no positive rule of degree $18$ for $n=3$, of degree $14$ for $n=4$, of degree $12$ for $n=5$, of degree $10$ for $n=28$, or of degree $8$ for $n=53$.
\end{proposition}

\begin{proposition}\label{prop:lower}
There is a positive rule of degree $17$ for $n=3$, of degree $13$ for $n=4$, of degree $11$ for $n=27$, of degree $9$ for $n=52$, and of degree $7$ for every $n\ge53$.
\end{proposition}

\section{Moment formulas}\label{sec:mom}

Let $\lambda=(\lambda_1,\dots,\lambda_r)$ be a partition of $k$ into $r\le n$ positive parts. Let $m_j$ be the number of parts equal to $j$, and put
\[
 M=\prod_j m_j!,\qquad (a)_b=a(a-1)\cdots(a-b+1),\qquad D_{n,k}=\prod_{j=0}^{k-1}(n+2j).
\]
Write $m_\lambda(y)$ for the sum of all \emph{distinct} monomials of type $\lambda$ in $y_1,\dots,y_n$. For $u$ uniform on $S^{n-1}$ and $y_i=u_i^2$,
\begin{equation}\label{eq:B}
 B_\lambda:=D_{n,k}\,\E\,m_\lambda(y)=\frac{(n)_r}{M}\prod_{i=1}^r(2\lambda_i-1)!!.
\end{equation}
Indeed the length and direction of a standard Gaussian vector are independent, its coordinates have even moments $(2j-1)!!$, and the $2k$-th moment of its length is $D_{n,k}$. There are $(n)_r/M$ distinct monomials.

At $v(s,x)$ we have $m_\lambda(y)=T_{\lambda,s}(x)/(s+x)^k$ with
\begin{equation}\label{eq:T}
 T_{\lambda,s}(x)=\frac{(s)_r}{M}+\frac{(s)_{r-1}}{M}\sum_{i=1}^r x^{\lambda_i}.
\end{equation}
The first term counts the monomials that avoid the exceptional coordinate and the second those that use it.

\section{Upper bounds}\label{sec:upper}

\begin{lemma}\label{lem:dual}
Let $P=\sum_\lambda c_\lambda m_\lambda$, where $\lambda$ runs over partitions of $k$ into at most $n$ parts. Suppose that $\sum_\lambda c_\lambda B_\lambda<0$ and that $\sum_\lambda c_\lambda T_{\lambda,s}(x)\ge0$ for all integers $0\le s<n$ and all real $x>0$. Then no positive rule on $S^{n-1}$ has degree $2k$.
\end{lemma}

\begin{proof}
A rule of degree $2k$ would express the negative number $\E P(y)$ as a combination of the nonnegative values of $P$ at generalized corner vectors, with positive coefficients.
\end{proof}

The argument applies to every positive measure supported on generalized corner vectors, not only to finite rules.

\begin{proof}[Proof of Proposition~\ref{prop:upper}]
For $n=3$ use the polynomial from the proof of \cite[Theorem~2.1]{HeoXu}, namely
\[
 y_1y_2y_3\prod_{i<j}(y_i-y_j)^2 .
\]
It has degree $18$ in $u$. It vanishes at every generalized corner vector, because either some coordinate is zero or two coordinates have equal magnitude, and it is positive almost everywhere on $S^2$.

For the other four cases we give $c_\lambda$ explicitly. We write $1123$ for the partition with parts $1,1,2,3$, and list coefficients in the order of the partitions.

\smallskip\noindent$(n,k)=(4,7)$, partitions $7,16,25,34,115,124,133,223,1114,1123,1222$:
\[ c=(0,\,1,\,-7,\,12,\,-15,\,59,\,-218,\,143,\,208,\,-592,\,1851). \]
$(n,k)=(5,6)$, partitions $6,15,24,33,114,123,222,1113,1122,11112$:
\[ c=(1,\,-8,\,19,\,-7,\,55,\,-120,\,583,\,-95,\,56,\,132). \]
$(n,k)=(28,5)$, partitions $5,14,23,113,122,1112,11111$:
\[ c=(0,\,640,\,-640,\,-622,\,744,\,-122,\,273). \]
$(n,k)=(53,4)$, partitions $4,13,22,112,1111$:
\[ c=(479,\,-138,\,222,\,-7,\,6). \]

By \eqref{eq:B} the scaled means $\sum_\lambda c_\lambda B_\lambda$ are the negative integers in Table~\ref{tab:cert}. For $s=0$ the sum in Lemma~\ref{lem:dual} is $c_{(k)}x^k\ge0$. For $1\le s<n$ let $a_0,\dots,a_k$ be the coefficients of $\sum_\lambda c_\lambda T_{\lambda,s}(x)$ in increasing order, with zeros retained, and let
\[
 H(X,Y)=\sum_{i=0}^k a_iX^iY^{k-i}.
\]
We must show $H\ge0$ on the quadrant $X,Y\ge0$. If all $a_i\ge0$ this is clear. Otherwise replace the list $a$ by the two lists
\[
 L(a),\qquad L(\operatorname{reverse}(a)),\qquad\text{where}\quad L(a)_i=\sum_{j=0}^i\binom{k-j}{i-j}a_j ,
\]
and repeat. These are the coefficient lists of $H(X,X+Y)$ and $H(X+Y,X)$. The two substitutions map the quadrant onto its parts above and below the diagonal, respectively, which cover it. So if the procedure ends with nonnegative lists only, then $H\ge0$ on the whole quadrant. It does end this way in all four cases, within the depths shown in Table~\ref{tab:cert}.
\end{proof}

\begin{table}[ht]
\centering
\begin{tabular}{@{}rrrrr@{}}
\toprule
$n$ & Excluded degree $2k$ & $\sum_\lambda c_\lambda B_\lambda$ & Maximum depth & Terminal lists\\
\midrule
$4$ & $14$ & $-12$ & $6$ & $27$\\
$5$ & $12$ & $-15$ & $7$ & $32$\\
$28$ & $10$ & $-1512$ & $10$ & $170$\\
$53$ & $8$ & $-4929$ & $13$ & $340$\\
\bottomrule
\end{tabular}
\medskip
\caption{The four certificates. The last column counts the final lists over all $1\le s<n$.}\label{tab:cert}
\end{table}

For $n=4$ the three starting lists, for $s=1,2,3$, are
\begin{align*}
 &(0,1,-7,12,12,-7,1,0),\\
 &(12,-128,390,-269,142,-29,2,0),\\
 &(120,-1464,4968,-2619,598,-66,3,0),
\end{align*}
so this case can be checked by hand.

\section{Constructions}\label{sec:lower}

\begin{proof}[Proof of Proposition~\ref{prop:lower}, cases $n\le52$]
We use the orbits of $v(s,x)$ for the following parameters $(s,x)$.

\smallskip\noindent$n=3$, degree $17$ ($k=8$):
\[(0,1),(1,2),(1,3),(1,19),(2,\tfrac17),(2,1),(2,5),(2,6),(2,22),(2,23).\]
$n=4$, degree $13$ ($k=6$):
\[(0,1),(1,1),(1,7),(2,\tfrac14),(2,\tfrac13),(2,6),(2,7),(3,3),(3,4).\]
$n=27$, degree $11$ ($k=5$):
\[(0,1),(1,1),(7,\tfrac12),(12,\tfrac72),(13,4),(24,8),(26,9).\]
$n=52$, degree $9$ ($k=4$):
\[(14,2),(15,2),(49,10),(51,\tfrac{21}2),(51,11).\]

In each case the number of orbits equals the number of partitions of $k$ into at most $n$ parts. Let $A_{\lambda j}=T_{\lambda,s_j}(x_j)$ and solve $Au=B$ with $B$ from \eqref{eq:B}. Give the $j$-th orbit the total mass
\[
 w_j=\frac{(s_j+x_j)^k\,u_j}{D_{n,k}},
\]
spread equally over its points. By \eqref{eq:B} and \eqref{eq:T} this rule integrates every $m_\lambda$ exactly, hence has degree $2k+1$. Testing $(\sum y_i)^k=1$ shows that $\sum_j w_j=1$. Exact rational elimination shows that each matrix $A$ is invertible and that every $w_j$ is strictly positive. The smallest masses are approximately $0.002133$, $0.008041$, $0.00004141$ and $0.02263$, in the order above. The ancillary Lean file lists integers that certify positivity and $Au=B$ without solving the system.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:lower}, case $n\ge53$]
This is Bajnok's construction \cite[Proposition~19, parts 2(a) and 2(b)]{Bajnok}. We include a short proof, which works for all $n\ge3$. Put $r=\lceil(n+4)/6\rceil$ and use ordinary corner vectors with $1$, $r$ and $n$ nonzero coordinates. If a corner vector has $1/Z$ nonzero coordinates, then $\sum y_i^2=Z$ and $\sum y_i^3=Z^2$. Since $\sum y_i=1$, every symmetric polynomial of degree at most three in $y$ is a combination of $1$, $\sum y_i^2$ and $\sum y_i^3$. So degree $7$ requires only that $Z$ have the moments
\[
 \mu=\E Z=\frac{3}{n+2},\qquad \nu=\E Z^2=\frac{15}{(n+2)(n+4)} .
\]
Quadratic interpolation at the three values $1,\,1/r,\,1/n$ gives total mass one and these two moments when the value $z$, with $a,b$ the other two values, has mass
\[
 \frac{\nu-(a+b)\mu+ab}{(z-a)(z-b)} .
\]
The numerators are
\[
 \frac{2(n-1)(6r-n-4)}{rn(n+2)(n+4)},\qquad
 \frac{-2(n-1)(n-2)}{n(n+2)(n+4)},\qquad
 \frac{(n-1)(n+4-3r)}{r(n+2)(n+4)}
\]
for $z=1$, $z=1/r$ and $z=1/n$ respectively, and the denominators are positive, negative and positive. By the choice of $r$ we have $1<r<n$, $6r\ge n+4$ and $3r\le n+4$, so all masses are nonnegative. Omit any orbit of mass zero.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
A positive rule of degree $2k+1$ has degree $2k$, and exactness in degree $2k$ implies exactness in degree $2k+1$. Combine Propositions~\ref{prop:upper} and~\ref{prop:lower} with Lemma~\ref{lem:proj}.
\end{proof}

\section{Averages over rotations}\label{sec:rot}

A unit quaternion $u=(u_0,u_1,u_2,u_3)\in S^3$ determines a rotation $R(u)\in SO(3)$, and uniform $u$ gives uniform $R$.

\begin{corollary}
Consider rules for the uniform measure on $SO(3)$ with positive weights, supported on rotations $R(u)$ with $u$ in finitely many $B_4$-orbits of generalized corner vectors, with constant weight on each orbit. The largest degree of polynomials in the entries of $R$ that such a rule can integrate exactly is six.
\end{corollary}

\begin{proof}
The entries of $R(u)$ are quadratic in $u$, so a rule of degree $13$ on $S^3$ integrates every polynomial of degree at most six in them. Conversely, each product $u_iu_j$ is an affine function of the entries of $R$. For instance $4u_0^2=1+\operatorname{tr}R$ and $4u_i^2=1+2R_{ii}-\operatorname{tr}R$ for $i>0$, and the sums and differences of off-diagonal entries give the products $4u_iu_j$ and $\pm4u_0u_k$. So exactness in degree seven in the entries of $R$ would give exactness in degree $14$ in $u$, which Proposition~\ref{prop:upper} excludes.
\end{proof}

\section{Verification}\label{sec:ver}

\subsection{Computation}
The ancillary script \texttt{anc/check.py} uses only exact rational arithmetic and the Python standard library. It recomputes the four scaled means, runs the subdivision procedure of Section~\ref{sec:upper}, and repeats the sign check by a different method, a rational Sturm sequence count of positive roots. It solves for the masses of Section~\ref{sec:lower} from individual monomials instead of the symmetric sums in \eqref{eq:T}, and it checks all lower moments as well. It also checks the masses for $53\le n<500$ in the last construction, which the proof above covers for all $n$.

\subsection{Lean}
The file \texttt{anc/Corner.lean} contains eight theorems, proved by kernel computation in Lean~4 without \texttt{sorry}. The theorems \texttt{obstruction4}, \texttt{obstruction5}, \texttt{obstruction28} and \texttt{obstruction53} state that the scaled mean has the value in Table~\ref{tab:cert} and that the subdivision procedure succeeds for every $0\le s<n$. The theorems \texttt{attain3}, \texttt{attain4}, \texttt{attain27} and \texttt{attain52} state that explicit integer multipliers are positive and satisfy all the moment equations of Section~\ref{sec:lower}, for an explicit list of the partitions of $k$ into at most $n$ parts. These are statements about integers. That the lists of partitions are complete is not part of the Lean statements, but the ancillary script generates them. The formulas \eqref{eq:B} and \eqref{eq:T}, Lemmas~\ref{lem:proj} and~\ref{lem:dual}, the correctness of the subdivision procedure, the cases $n=3$ (upper bound) and $n\ge53$ (construction), and Section~\ref{sec:rot} are proved in the text only.

\section*{Methodology statement}
This paper is primarily the work of AI systems. OpenAI Codex selected the problem from the literature, found the certificates and the rules, wrote the proofs, the script and the Lean file, and drafted the text. Anthropic's Claude Code and OpenAI Codex then each reviewed the draft. The reviews recomputed the certificates and rules in exact arithmetic and compared the citations with the sources. They found that the first draft presented known parts of Theorem~\ref{thm:main} as new, and this was corrected. Claude Code repeated the literature search and prepared the present version. Philip Youssef directed the project and is responsible for the submission. At the time of submission no human has checked the proofs in detail. An earlier draft was posted at \url{https://github.com/phyous/math} in December 2026, and this version replaces it.

\end{document}